\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=23mm,bottom=22mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{153347}
\definecolor{link}{HTML}{11625F}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
  pdftitle={Detecting ordinary nullity of connecting maps out of special orthogonal groups},
  pdfauthor={Nuutti Kuosa},pdfsubject={Algebraic topology}]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F_2}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\BSO}{B\mathrm{SO}}
\newcommand{\Sq}{\mathrm{Sq}}
\newcommand{\fib}{\operatorname{hofib}}

\newcommand{\Sp}{\mathbb S}
\newcommand{\st}{\mathrm{st}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\id}{\mathrm{id}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\title{\vspace{-2em}\bfseries\LARGE\color{ink}Detecting ordinary nullity of connecting maps\\[2pt] out of special orthogonal groups}
\author{Nuutti Kuosa}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
Let $f:E\to B\mathrm{SO}(q)$ admit a homotopy section after completion
at each prime. For simply connected fibers of finite type this
already forces the connecting map $i:\mathrm{SO}(q)\to F$ to be null.
Allowing arbitrary fibers, we prove a sharp connectivity threshold
of eight in ranks seven and eight. For an $8$-connected fiber $F$, $i$ is
null-homotopic exactly when it induces zero on $H_{11}(-;\mathbb Z)$.
At connectivity seven its restriction to $G_2$ can give a stable
map of order three inducing zero on every stable homotopy group,
already on the $11$-skeleton.
For $q=2k+1$ or $2k+2$, $k\ge2$, a $(4k-2)$-connected fiber suffices
for detection in degree $4k-1$. In this range nullity is equivalent
to the existence of a lift to $E$ of twice the homology class dual
to $p_k$. In odd rank the test survives one degree lower
with an additional cap product condition on the lift.
We give examples at connectivity $4k-2$ in which all maps from double
suspensions to $B\mathrm{SO}(q)$ lift but the evaluation map from
$\Sigma\mathrm{SO}(q)$ does not. For every odd
prime $p$ dividing $k$ we construct a $(4k-2p+1)$-connected fiber
whose connecting map gives a nonzero stable ghost of order $p$.
It vanishes after smashing with the integral homology spectrum
and its smash square is null before stabilization.
\end{abstract}

\section{What does one homology group detect?}

Given a map $f:E\to B=\BSO(q)$, consider the sequence
\[
 G=\SO(q)\simeq\Omega B\xrightarrow{i} F\longrightarrow E\xrightarrow{f} B .
\]
We ask whether $i$ is null-homotopic as a map to the original fiber.
For the change of frame action on Haefliger structures
\cite{Hurder,Kuosa}, the discussion of the Hurder--Vogt problem
in \cite[Question~9.2 and p.~33]{NY} also asks whether all the
induced homomorphisms on homotopy groups vanish. We separate the analogous
questions for general maps to $B$ with sections after completion at each prime.
In the examples of Corollary~\ref{cor:spheres} even maps from double
suspensions lift, although a map from a single suspension need not.
The distinction between two homology groups will be central.
The homomorphism induced by $i$ tests the orbit itself. The image of
$f_*$ measures which cycles on the base lift. At a particular connectivity
these two tests give different answers.

All spaces have CW type. Unless otherwise specified, we use connected
spaces, based maps, homotopy fibers and integral homology.
We assume throughout the main theorems that for each prime $\ell$ the
mod-$\ell$ homology localization $f^\wedge_\ell$ has a homotopy section.
This agrees with prime completion for the nilpotent spaces used here.
No compatibility among sections or finite generation of the homology or
homotopy groups of $F$ is required. For simply connected $F$, either
finite type of $F$ or the existence of sections after localization
at every prime would already force nullity, as explained in
Section~\ref{sec:sharp}. Put
\[
 k\ge2,\qquad q\in\{2k+1,2k+2\},\qquad m=4k,\quad n=m-1,\quad r=m-2 .
\]
Write $z_k\in H_m(B)$ for an integral class pairing to one with $p_k$
and to zero with every decomposable rational class in degree $m$.
Section~\ref{sec:norm} constructs it and shows that $2z_k$ is canonical.

\begin{mainthm}\label{main:both}
If $F$ is $(n-1)$-connected, then
\[
 i\simeq *\quad\Longleftrightarrow\quad H_n(i)=0
 \quad\Longleftrightarrow\quad 2z_k\in f_*H_m(E).
\]
\end{mainthm}

Write $\rho_2$ for coefficient reduction and
$C_f(x)=f^*w_2\frown\rho_2 x\in H_r(E;\F)$ for $x\in H_m(E)$.

\begin{mainthm}\label{main:odd}
If $q=2k+1$ and $F$ is $(n-2)$-connected, then
\[
 i\simeq *\quad\Longleftrightarrow\quad H_n(i)=0
 \quad\Longleftrightarrow\quad
 \exists x\in H_m(E)\quad f_*x=2z_k,\quad C_f(x)=0 .
\]
\end{mainthm}

The two conditions on $x$ must hold for the same lift. The following
examples show how changing the mixed term of a defining cohomology class
can force every lift to have nonzero cap product.

\begin{mainthm}\label{main:pair}
For each $q\in\{2k+1,2k+2\}$ there are maps $f_0,f_1$ satisfying the section
hypotheses, with fibers of type $S^r\times K(\Q/\Z,n)$, such that
\[
 (f_0)_*H_m(E_0)=(f_1)_*H_m(E_1)
 =\{a\in H_m(B):\langle p_k,a\rangle\in 2\Z\}.
\]
Both maps lift $2z_k$, but only $f_0$ admits such a lift with zero
cap product. We have $i_0\simeq *$ and $H_n(i_1)\ne0$.
\end{mainthm}

\begin{mainthm}\label{main:small}
For $q=7,8$ and $F$ 8-connected,
\[
 i\simeq *\quad\Longleftrightarrow\quad H_{11}(i)=0.
\]
In rank eight it suffices to test $H_{11}(i|_{\SO(7)})=0$.
\end{mainthm}

For $q=7$ and $8$ the general homology tests require connectivity
$9$ and $10$, respectively. Theorem~\ref{main:small} uses the subgroup
$G_2$ to handle two stable stems at once. In those ranks the examples of
Theorem~\ref{main:pair} have 9-connected fibers and hence also meet
the 8-connectivity hypothesis. Thus a lift of $2z_3$ alone cannot
replace the degree-eleven test. The scope of the cap criterion for
ordinary nullity in general even rank at connectivity $n-2$ is left open.
Already for $q=6$ at this connectivity the Euler sphere has dimension
$c=5$, beyond the automatic contraction range in
Proposition~\ref{prop:coordinate}.

The next pair separates nullity from the combined evidence of all
ordinary homology and homotopy groups. Fix an odd prime $p\le 2k-1$
and put
\[
 h=(p-1)/2,\qquad s=k-h,\qquad d=4s=m-2(p-1),\qquad D=\Q/\Z .
\]

\begin{mainthm}\label{main:invisible}
In both ranks there are maps $f_0,f_1$ to $B$ with homotopy sections
after completion at every prime and the same homotopy fiber up to
equivalence. The fiber $F$ is exactly $(4k-2p+1)$-connected and is an infinite
loop space whose only
nonzero homotopy groups are $\pi_dF=\Z$ and $\pi_nF=D$.
The integral Hurewicz map satisfies
\[
 \ker\bigl(\pi_nF\longrightarrow H_n(F;\Z)\bigr)\cong\Z/p .
\]
Both maps $f_t$ are surjective on integral $H_m$. Both connecting maps are zero on
all positive homotopy groups and on reduced homology and cohomology
with arbitrary constant abelian coefficients. They become null after every
prime completion. We have $i_0\simeq *$ and, for this family,
\[
 p\mid k\quad\Longleftrightarrow\quad i_1\not\simeq *
       \quad\Longleftrightarrow\quad \Sigma^\infty i_1\ne0 .
\]
When $p\mid k$, the map $i_1$ is rationally null and its localization
at a prime $\ell$ is essential precisely for $\ell=p$.
\end{mainthm}

A map of spectra is a \emph{ghost} if it induces zero on every
homotopy group \cite[\S7.1]{Christensen}. All suspension spectra
below are reduced. The next assertion concerns the map to
$\Sigma^\infty F$ itself.

\begin{mainthm}\label{main:ghost}
In the family of Theorem~\ref{main:invisible}, $\Sigma^\infty i_1$
is a ghost and $H\Z\wedge\Sigma^\infty i_1=0$.
When $p\mid k$ the ghost has additive order $p$ and remains
nonzero on the $n$-skeleton of any CW structure on $G$.
The map $i_1$ is null on the $(n-1)$-skeleton and its based
smash square $i_1\wedge i_1$ is null-homotopic.
\end{mainthm}

The maps also vanish in periodic real and complex $K$-theory and
in Morava $K$-theory at every prime and every positive finite
height, in both homology and cohomology
(Corollary~\ref{cor:theories}).

Let $c_0(q)$ be the least $c\ge1$ for which $H_n(i)=0$ implies
$i\simeq *$ for every $c$-connected fiber under the completed
section hypotheses, without a finite-type restriction. For $p=k=3$, Theorem~\ref{main:invisible}
gives a 7-connected fiber. Together with Theorem~\ref{main:small}
this proves the following result.

\begin{cor}\label{cor:sharp}
We have $c_0(7)=c_0(8)=8$. For $p=k=3$ in either rank,
the restriction of $i_1$ to $G_2\subset\SO(7)\subseteq G$
induces a nonzero stable ghost of order three, already on the
$11$-skeleton of $G_2$.
\end{cor}

More generally, every odd prime divisor $p$ of $k$ gives the lower
bound $c_0(q)\ge4k-2p+2$. We prove the restriction assertion and
discuss these bounds in Section~\ref{sec:sharp}.

The graph of $f$ identifies the cap product correction in relative
homology. For the positive results we reduce the orbit to one rational
sphere. The even rank proof uses a class on the suspension of a four-frame
manifold. The odd rank proof uses a Steenrod square on a Thom summand.

\paragraph{Relation to previous work.}
Hurder's product argument \cite[\S2]{Hurder} contracts orbits by
multiplying subspaces. In the Riemannian problem Hurder also uses
the transgression of $p_k$ to test degree $4k-1$ in the two ranks
considered here \cite[proof of Proposition 3.5]{Hurder}.
The criterion of \cite[\S3]{Kuosa} gives automatic nullity at
connectivity $n$. The projective tests in \cite{Five,Seven} concern
specific normal classifiers. Here we retain the last sphere in the product.
Theorems~\ref{main:both} and~\ref{main:odd} detect its contribution
below connectivity $n$ for general $f$ with completed sections.
The counterexamples make no assertion about the smooth normal classifier.
The use of a Stiefel splitting and Steenrod operations for orbits has a
precedent in the treatment of actions of $\SO(6)$ on 12-connected
spaces in \cite{Frame}. Our even-rank argument constructs a class
on four frames that admits an integral realization after one suspension.

Kahn and Hoo \cite{Kahn,Hoo} studied maps inducing zero on homotopy
groups by means of Postnikov systems. Arkowitz and Strom \cite{AS}
compare tests by spheres, Moore spaces and suspensions.
Our examples arise as connecting maps over $\BSO(q)$ with completed
sections. In Theorem~\ref{main:invisible} the same reduced power that removes
a homology class from the fiber decides whether the connecting
map is null. The calculation on orthogonal generators is due to
Borel and Serre \cite[\S14]{BS}.

Maruyama \cite[proof of Theorem~4.3]{Maruyama} studies self-maps
of $G_2$ that vanish on homotopy groups. At the prime $3$ his
generator is a composite $G_2\to S^{14}\to G_2$ through the
top-cell collapse.
Our map out of $G_2$ has a different target and remains stably
essential on the $11$-skeleton.

Theorem~\ref{main:ghost} combines the obstruction calculation on $G$
in Section~\ref{sec:invisible} with stable divisibility. Ghosts with finite source are
classical \cite[\S\S7.1--7.2]{Christensen}. Here they occur as connecting
maps with completed sections and vanish after smashing with $H\Z$.
The examples have finite source
and infinite target. Indeed $H_n(F)$ contains a copy of
$D/(\Z/p)$ by \eqref{eq:primeedge} and \eqref{eq:kernelp}, so $\Sigma^\infty F$ is
not finite. Freyd's generating hypothesis concerns maps between
two finite spectra \cite[Conjecture~1.1]{Hovey}.

\section{The integral suspension}\label{sec:norm}
Let $G_0=\SO(2k+1)$ and write $j:G_0\to G$ for the identity or the
inclusion fixing the first basis vector. Denote the manifold of orthonormal $a$-frames in
$\R^b$ by $V_{b,a}$. Let $T=V_{2k+1,2}$ and $P:G_0\to T$ be the
two-frame projection. Here $T$ is the unit sphere bundle of $TS^{2k}$.
The tangent bundle has Euler number two. Thus $H^*(T)$ is $\Z$ in degrees $0,n$, is $\Z/2$
in degree $2k$, and vanishes elsewhere. Choose an orientation class
$\omega\in H^n(T)$.

\paragraph{The characteristic cycle.}
For a partition $\lambda=(\lambda_1,\ldots,\lambda_l)$ of $k$ use the
classifying map on $\prod_i\mathbb{CP}^{2\lambda_i}$ for the sum of the
underlying real tautological lines and a trivial complement to rank $q$.
Let $c_\lambda$ be the image of its fundamental class. With $a_j$ the
multiplicities of the parts, take
\begin{equation}\label{eq:newton}
 z_k=\sum_{\lambda\vdash k}(-1)^{k-l}
       \frac{k(l-1)!}{\prod_j a_j!}\,c_\lambda.
\end{equation}
The coefficients are integral by expanding $k=\sum j a_j$ in the
numerator and using multinomial coefficients. For instance
$z_3=3c_{(3)}-3c_{(2,1)}+c_{(1,1,1)}$.
To verify the formula, stabilize and use the product induced by Whitney
sum on $H_*(\BSO;\Q)$. The series $C(t)=1+\sum_{j\ge1}c_{(j)}t^j$
is group-like for the diagonal coproduct. This follows from the
projective space diagonal, since terms of real degree $2\bmod 4$
vanish after stabilization over $\Q$. Thus the primitive element
$(-1)^{k-1}k[t^k]\log C(t)$, which expands to \eqref{eq:newton},
annihilates decomposable Pontryagin monomials. Only the all-ones
partition pairs nontrivially with $p_k$, with value one. Every test
bundle contains a trivial line, so terms containing the Euler class
pair to zero. The rational polynomial description of $H^*(B;\Q)$
\cite[Chapter 7]{BCM} now gives uniqueness modulo torsion.

\paragraph{A class on the group.}
Set $\theta=P^*\omega$ in odd rank. In even rank put $W=V_{2k+2,3}$.
Projection onto the first vector fibers $W$ over $S^{2k+1}$ with fiber
$T$. The restriction $H^n(W)\to H^n(T)$ is an isomorphism by the
two-column Serre spectral sequence. The possible differential target
has fiber degree $2k-1$ and the other term on the diagonal has fiber
degree $2k-2$, both zero. Take $\omega_W$ restricting to $\omega$ and
let $\theta$ be its pullback along $G\to W$. In both ranks
$j^*\theta=P^*\omega$.

\begin{lemma}\label{lem:susp}
There is a class $y\in H_n(G_0)$ with
$\langle\theta,j_*y\rangle=1$. With compatible choices of signs,
homology suspension $s:H_n(G)\to H_m(B)$ satisfies
\[
 s(a)=2\langle\theta,a\rangle z_k .
\]
\end{lemma}
\begin{proof}
The normalization is classical. In \cite[Appendix II, \S\S30.10--30.11,
pp.~376--378]{BH} take ambient dimension $2k+1$ and index $k$.
Here is a direct proof in this case, including $k=1$ for induction.
Over the unit sphere bundle of the universal oriented $(2k+1)$-plane
bundle take the oriented complement $\zeta$ of the first vector.
Let $(D_\zeta,S_\zeta)$ be its disk and sphere bundles and
$\tau:D_\zeta\to BG_0$ the composite projection. Then $S_\zeta$
is the associated two-frame bundle. The relative class $Ue(\zeta)$,
where $U$ is the integral Thom class, has absolute image
$e(\zeta)^2=\tau^*p_k$, with pullbacks understood.

Choose normalized integral cocycles $Q\in C^m(BG_0,*)$ and
$Z\in C^m(D_\zeta,S_\zeta)$ representing $p_k$ and $Ue(\zeta)$,
respectively. Take a cochain $b$ with $db=\tau^*Q-Z$. The fiber pair
over the basepoint is the disk and sphere pair of $TS^{2k}$, with
boundary $T$. Here $\tau^*Q$ restricts to zero as a cochain. The boundary
isomorphism therefore sends $[b|_T]$ to the restriction of $-[Z]$. This evaluates to $\pm2$ on the relative
fundamental class by the Thom isomorphism and the Euler number.
On $S_\zeta$ the differential of $b$ is $\tau^*Q$. Pull back along
the two-frame projection $EG_0\to S_\zeta$ and restrict to the fiber.
By the boundary isomorphism for $(EG_0,G_0)$ this computes cohomology
suspension, giving $\sigma p_k=\pm 2P^*\omega$ integrally.

For $1\le j\le k$ choose integral halves $h_j$ of $\sigma p_j$
on $G_0$. They exist since $\rho_2p_j=w_{2j}^2$ and suspension
kills products of positive degrees. We claim $\prod_j h_j$ evaluates
to $\pm1$ on $G_0$. The top factor agrees up to sign and two-torsion
with $P^*\omega$, and torsion does not affect the evaluation. For
$k=1$ the projection $P$ is a homeomorphism. For $k>1$ the restrictions
of the lower factors to the oriented fiber $\SO(2k-1)$ are again
halves of the corresponding suspensions. Integration over this fiber
and induction prove the claim. Capping the fundamental class with
the lower factors and choosing the sign gives $y$.

We verify that no decomposable term enters on passing to even rank.
The rational homotopy degrees of $G_0$ are $4a-1$ for $1\le a\le k$.
For $G=\SO(2k+2)$ there is also the Euler degree $2k+1$.
Indeed, represent the polynomial generators of $H^*(B;\Q)$ by maps
to rational Eilenberg--Mac Lane spaces and loop the resulting rational
equivalence. The restrictions of the generators show that a rational
homotopy basis for $\SO(2k-1)$ extends by one sphere map
$\gamma:S^n\to G_0$ and, in even rank, by one Euler sphere. Multiply
the sphere representatives with the $\SO(2k-1)$ factors last. This is
a rational equivalence by its restrictions to the factors and nilpotence.
The frame projection forgets all the last factors. Consequently
$\theta$ pulls back in degree $n$ from $S^n$ alone, even in the product
$S^n\times S^{2k+1}$. The same is true of $\sigma p_k$ by primitivity.
Restriction to $G_0$ gives $\sigma p_k=\pm 2\theta$ rationally.

Pairing with $p_k$ and with decomposables proves the asserted identity
for $s$ rationally. Every mod-two class in degree $m$ on $B$ is a sum
of products of positive-degree classes since $m>q$ and
$H^*(B;\F)=\F[w_2,\ldots,w_q]$. Hence $s(a)$ reduces to zero modulo
two. The difference in the asserted identity is torsion and divisible
by two. At this point we use the classical fact that torsion in $H_m(B)$
is killed by two. This follows from
\cite[\S\S30.5--30.6]{BH}, finite type and universal coefficients.
If $2b$ is torsion then so is $b$, whence $2b=0$. This also
proves independence of $2z_k$ from the choice modulo torsion.
\end{proof}

\section{The correction in relative homology}\label{sec:relative}

We give one proof of the homological assertions in
Theorems~\ref{main:both} and~\ref{main:odd}. The mixed group that
appears below is classical. Ganea's fiber--cofiber theorem identifies
the homotopy fiber of $E\cup_F CF\to B$ with the join $F*\Omega B$
\cite[Theorem 1.1]{Ganea}. Its first possible reduced homology group
is the mixed term below. Compare also \cite[Proposition 2.1 and
Theorems 2.2--2.3]{Ganea}. We need its concrete image in the
total space to decide which lift works.

Replace $f$ by a fibration, put $M_f=H_m(E,F)$, and write
$p_{M_f}:M_f\to H_m(B)$ and $j_E:H_m(E)\to M_f$ for projection and passage to
relative homology. Assume for this section that $F$ is $(r-1)$-connected.
Define $c_{M_f}:M_f\to H_r(E;\F)$ by reducing modulo two, applying the graph
\[
 (E,F)\longrightarrow(B\times E,\{*\}\times E),\qquad
 e\longmapsto(f(e),e),
\]
and evaluating the $(2,r)$ K\"unneth component on $w_2$ in its first
factor. By the definition of cap product, $c_{M_f}j_E=C_f$.

\begin{lemma}\label{lem:mixed}
Suppose $H_n(E;\F)\to H_n(B;\F)$ is onto. Then
\[
 (p_{M_f},c_{M_f}):M_f\longrightarrow H_m(B)\oplus H_r(E;\F)
\]
is injective. The kernel of $p_{M_f}$ is identified under $c_{M_f}$ with
the image of $H_r(F;\F)$ in $H_r(E;\F)$. If $F$ is $r$-connected,
$p_{M_f}$ is an isomorphism without the surjectivity hypothesis.
\end{lemma}
\begin{proof}
In the absolute mod-two homology Serre sequence the only possible
differential into $(0,r)$ comes from $(r+1,0)$. It vanishes by the edge
surjectivity in degree $n=r+1$. Thus
$H_r(F;\F)\to H_r(E;\F)$ is injective.

Use the integral relative Serre sequence for the base pair $(B,*)$.
Its second page is $H_s(B,*;H_t(F))$. Columns zero and one vanish,
and in total degree $m=r+2$ the only possibilities are
\[
 (m,0): H_m(B),\qquad (2,r): H_r(F)/2H_r(F).
\]
Here $H_2(B)=\Z/2$. The first term survives since any possible
target of positive fiber degree lies in column zero or one once that
degree reaches $r$. The second term has no outgoing differential.
An incoming differential from $(m+1,0)$ must still be excluded.

Compare by the graph and coefficient reduction to the relative sequence
of the product over $B$ with fiber $E$, over $\F$. This sequence
collapses by cross products. On page two at $(2,r)$ the comparison,
after evaluating the base generator, is
\[
 H_r(F)/2H_r(F)\xrightarrow{\cong}H_r(F;\F)
 \lhook\joinrel\longrightarrow H_r(E;\F).
\]
The first arrow uses $H_{r-1}(F)=0$. The second is the injection just
proved. A first nonzero incoming differential would contradict this
injection by naturality. In the resulting filtration the mixed term is
exactly $\ker p_{M_f}$, and the product projection defining $c_{M_f}$ restricts
there to the indicated injection. This proves the assertions without
a splitting of the integral filtration. When $H_r(F)=0$, only the base
term remains.
\end{proof}

A section after completion at two implies the surjectivity in the
lemma because the completion units are mod-two homology equivalences.
To apply the lemma, lift the paths in the evaluation $G\times I\to B$
starting at a fixed point of the fiber. This gives a map of pairs
$(CG,G)\to(E,F)$ with boundary $i$, and hence a homomorphism
$\Gamma:H_n(G)\to M_f$. With compatible signs,
\begin{equation}\label{eq:cone}
 \partial\Gamma(a)=i_*a,\qquad
 p_{M_f}\Gamma(a)=s(a),\qquad c_{M_f}\Gamma(a)=0 .
\end{equation}
For the last equality pair with $w_2\times u$ for
$u\in H^r(E;\F)$, taking $w_2$ relative to the basepoint. The
absolute class $u$ pulls back to zero on the contractible cone.
Field cohomology separates homology classes in all dimensions.

Write $y_G=j_*y$. Lemmas~\ref{lem:susp} and~\ref{lem:mixed} give
$\Gamma(a)=\langle\theta,a\rangle\Gamma(y_G)$.
If $i_*y_G=0$, exactness gives $x\in H_m(E)$ with
$j_E x=\Gamma(y_G)$. Hence $f_*x=2z_k$ and $C_f(x)=0$.
Conversely these two equations force $j_E x=\Gamma(y_G)$ by
injectivity, and \eqref{eq:cone} then gives $H_n(i)=0$.
When $F$ is $r$-connected, equality after $p_{M_f}$ suffices by itself.
In particular the uncorrected \emph{homological} criterion in
Theorem~\ref{main:both} uses no completed sections. The argument for
the corrected homological criterion uses only the displayed
surjectivity, and works in either rank.

\section{Two lifts with different consequences}\label{sec:examples}

We prove Theorem~\ref{main:pair} independently of the unstable
argument. In either rank put $D=\Q/\Z$, $Y=B\times S^r$ and let $p,v$
be the two projections. Let $u\in H^r(S^r;\F)$ be the generator and
$\iota:\F\to D$ send $1$ to $1/2$ modulo integers. In $D$-cohomology
write $p_k/b$ for the image of $p_k$ under $1\mapsto 1/b\bmod\Z$.
Use the classes
\[
 \psi_0=p^*(p_k/2),\qquad
 \psi_1=p^*(p_k/4)+\iota_*(p^*w_2\smile v^*u)
 \quad\text{in }H^m(Y;D).
\]
Represent them by maps to $K(D,m)$, let
$g_a:E_a=\fib(\psi_a)\to Y$ be the projections, and put $f_a=p g_a$
for $a=0,1$. Restriction to $\{*\}\times S^r$ is null, so
$F_a\simeq S^r\times K(D,n)$.

On $B\times\{*\}$ the two classes are $p_k/b_a$ with $b_0=2,b_1=4$.
Let $X_a$ be the homotopy fiber of the corresponding \emph{rational}
class on $B$. Reduction to $D$ gives a map $X_a\to E_a$ over $B$.
The projection $X_a\to B$ has fiber $K(\Q,n)$, acyclic in positive
degrees over every prime field. Thus it is a mod-$\ell$ equivalence
for each prime $\ell$. Composing its inverse after completion with
the completed map into $E_a$ gives the required section.

The image of $(g_a)_*$ in degree $m$ is the kernel of evaluation of
$\psi_a$. Indeed the first positive fiber row for $g_a$ is $n$, so
the only possible differential from $(m,0)$ is $d_m$ to $(0,n)$,
with target $D$ and no earlier quotients. Comparison to the path
fibration of $K(D,m)$ identifies it with evaluation up to sign.
Let $b$ generate $H_2(B)=\Z/2$ so that $\rho_2 b$ pairs to one with
$w_2$, as seen on the underlying real plane of the complex Hopf
line over $S^2$ with trivial summands. In
\[
 H_m(Y)=H_m(B)\oplus(\Z/2)\{b\times [S^r]\},
\]
write a class as $(z,\delta)$ and set $P_z=\langle p_k,z\rangle$.
The evaluations are $P_z/2$ and $P_z/4+\delta/2$, respectively.
Each can be zero for some $\delta$ precisely when $P_z$ is even.
This proves equality of the projected images.

Restriction to the base slice gives a map of fibrations over $B$.
On fibers it is the inclusion of $K(D,n)$ at the sphere basepoint,
with a left inverse, using a based trivialization on $S^r$.
By naturality the connecting map factors through this inclusion by
the loop of the slice class. For $\psi_0$ it is null, since
$\rho_2 p_k=w_{2k}^2$ and cohomology suspension annihilates products
of positive degrees. For $\psi_1$ it evaluates on $j_*y$ as
$\pm 2/4=1/2$ in $D$ by Lemma~\ref{lem:susp}. Thus $H_n(i_1)\ne0$.

For $2z_k$ the possible values of $\delta$ are $0,1$ in the first
example and only $1$ in the second. Since the fiber $K(D,n)$ of
$g_a$ is $r$-connected, $(g_a)_*$ is an isomorphism in degree $r$
over $\F$. For any lift $x$ with $(g_a)_*x=(2z_k,\delta)$, naturality
gives
\[
 (g_a)_*C_{f_a}(x)
 = p^*w_2\frown\rho_2 (2z_k,\delta)
 = \delta[\{*\}\times S^r]\quad\text{in }H_r(Y;\F).
\]
Thus $f_0$ admits lifts of both kinds and $f_1$ admits only lifts
with nonzero cap. For example, in ranks five and six the common
lifted class is $2c_{(1,1)}-4c_{(2)}$ and the distinguishing cap
is in degree six.

\begin{remark}
Using just the base slice with $p_k/2$ gives a fiber $K(D,n)$
at the stronger connectivity. The connecting map is null although
$z_k$ does not lift, even modulo torsion. This explains the coefficient
two in Theorem~\ref{main:both}. Conversely, under the assumptions
of Theorem~\ref{main:both} or~\ref{main:odd}, a lift of $z_k$ modulo
torsion always suffices. Doubling the lift kills the error and gives
zero cap product.
\end{remark}

\subsection*{Spheres and suspensions}

Let $\varepsilon:\Sigma G\to B$ be adjoint to the chosen equivalence
$G\simeq\Omega B$. A map $\Sigma X\to B$ with adjoint $b:X\to G$
lifts through $f$ up to homotopy exactly when $ib\simeq *$.
This follows by adjunction and exactness of
$[X,\Omega E]_*\to[X,\Omega B]_*\to[X,F]_*$.
Taking $X=G$ and $b=\id$ gives
\[
 i\simeq *\quad\Longleftrightarrow\quad
 \varepsilon\text{ lifts}\quad\Longleftrightarrow\quad
 \text{every map }\Sigma X\to B\text{ lifts for every }X .
\]
Here $X$ ranges over based CW complexes, possibly disconnected, and
suspensions are reduced. Testing only spheres amounts to the vanishing
of every $\pi_j(i)$ for $j\ge1$, since $B$ is simply connected.
Lifting every map from a double suspension is equivalent to
$ib\simeq *$ for every $b:\Sigma X\to G$, or equivalently to
$\Omega i\simeq *$ by adjunction \cite[Lemma~2.4]{AS}. Indeed take a
based CW model of $\Omega G$, including both components, as $X$.

For the oriented smooth Haefliger normal classifier the condition
$i\simeq *$ says that every oriented $q$-plane bundle over a suspension
occurs, up to oriented isomorphism, as the normal bundle of a
transversely oriented smooth Haefliger structure.
Hurder gave the test by $\varepsilon$ in the $C^2$ setting
\cite[F.5.4]{List} and used adjunction to lift maps from suspensions of
finite complexes under his product hypotheses \cite[Corollary~1.4]{Hurder}.
In ranks seven and eight Theorem~\ref{main:small} reduces this condition
to $H_{11}(i)=0$. Indeed the Mather--Thurston bound gives
$(q+1)$-connectivity of the framed fiber \cite[Theorem~3.3]{Flat}.
Linear germs lift the comparison $B(\SO(q)^\delta)\to B$ from discrete
rotations. The framed fiber and $B$ are simply connected, so the
argument via the Jackowski--McClure--Oliver decomposition in
\cite[Lemma~2.1]{Kuosa} gives the completed sections.
For the geometric nullity proof in these ranks see the preprint \cite{Seven}.

Vogt also asked about reduced homology over fields of characteristic
zero \cite[F.2.3]{List}. We now return to general maps to $B$.
In \cite[Proposition~4.2]{Kuosa} and the rank-seven example in
\cite[\S1]{Seven}, a sphere detects non-nullity. Here even double
suspensions can miss it. We use the classical fact that a decomposable
class vanishes on suspensions. The point is to realize the obstruction
by a connecting map at the optimal connectivity.

\begin{cor}\label{cor:spheres}
For every $q\ge5$ there is a map $f$ with sections after completion
at each prime such that every map from a sphere or a double suspension
to $B$ lifts, yet $\varepsilon$ does not lift. In these examples
$\Omega i\simeq *$ and $i$ induces zero on reduced homology over every
field, although $H_n(i;\Z)\ne0$.
Among maps with sections after completion at each prime for which
the sphere, double suspension and field tests pass but $\varepsilon$
does not lift, the largest possible fiber connectivity is $n-1$.
If $2z_k$ must also lift in homology, the maximum is $n-2$.

The pair constructed in the proof of Theorem~\ref{main:pair} attains
the second bound. Both maps pass the sphere, double suspension and
field tests and have the same fiber type and the same image on $H_m$
containing $2z_k$. Only $f_0$ admits a lift of $\varepsilon$.
\end{cor}
\begin{proof}
First take the base slice $f:\fib(p_k/4)\to B$ from the construction
of $f_1$. Its fiber is $K(D,n)$ and the same rational lift gives the
completed sections. Up to sign the connecting class is
\[
 \sigma(p_k/4)=\iota_*\rho_2\theta\quad\text{in }H^n(G;D).
\]
Indeed both sides evaluate on $a\in H_n(G)$ as
$\langle\theta,a\rangle/2+\Z$ by Lemma~\ref{lem:susp}, and $D$ is
injective. The value on $j_*y$ is $1/2+\Z$, so the class has order
two and the sign is immaterial. Now
$G\cong V_{q,q-1}$ has mod-two cohomology generated in degrees
$1,\ldots,q-1$ \cite[Corollary~2.2]{CMV}. Since $n>q-1$,
every mod-two class in degree $n$ is a sum of products of
positive-degree classes. Thus $b^*\rho_2\theta=0$ and hence
$b^*\sigma(p_k/4)=0$ for every $b:\Sigma X\to G$. The same holds
for maps to $G$ from any co-$H$-space. This proves lifting for double suspensions,
including spheres of dimension at least two. The circle is automatic.

The coefficient map $1\mapsto 1/4+\Z$ factors through $\Q$.
Thus the connecting map factors through $K(\Q,n)\to K(D,n)$.
The first space is acyclic over each prime field of positive
characteristic and the second is rationally acyclic, as recalled in
Section~\ref{sec:invisible}. Extension of scalars gives the field tests.
In fact the first space is acyclic with any torsion coefficients, by
successive extensions for finite groups and passage to filtered colimits.

The inclusion of the slice postcomposes this connecting map with
the split inclusion of $K(D,n)$ into the fiber of $f_1$.
Thus all the vanishings and the nonzero integral evaluation persist
at connectivity $n-2$. The remaining assertions about the pair follow
from Theorem~\ref{main:pair}. For the upper bounds use
Theorem~\ref{main:both}, proved independently in
Sections~\ref{sec:relative}, \ref{sec:reduction} and~\ref{sec:even}. It forces
nullity at connectivity $n$ since $H_n(F)=0$, and already at
connectivity $n-1$ if $2z_k$ lifts.
\end{proof}

Under the same section hypothesis, imposing $(q+1)$-connectivity
allows this failure exactly for $q=5$ and $q\ge7$ among ranks $q\ge5$,
since $n=4k-1$.
If $2z_k$ must also lift, the range is exactly $q\ge7$.
These are not counterexamples for the Haefliger normal classifier.

Here $H_n(i)\ne0$ implies $\Sigma^\infty i\ne0$. In ranks seven and
eight the example in Section~\ref{sec:invisible} escapes the integral
test at connectivity seven, below the Mather--Thurston bound in both
ranks. Its odd-prime obstruction requires a different argument.

\section{Reduction to a rational sphere}\label{sec:reduction}

We now use the completed sections at all primes. We include the
comparison argument, following the method of \cite[\S3]{Kuosa}, so that
the passage to the integral target is explicit.

\begin{lemma}\label{lem:lift}
If $F$ is $c$-connected with $c\ge3$, there is a $(c-1)$-connected
rational space $A$ carrying a right $G$-action, an equivariant map
$v:A\to F$ in orbit models, and an orbit $a:G\to A$ with $va\simeq i$.
\end{lemma}
\begin{proof}
Write $\widehat Z=\prod_\ell Z_\ell^\wedge$. Form
$\mathcal D=B\times^h_{\widehat B}\widehat E$, with a section $s:B\to\mathcal D$ and
a comparison $\kappa:E\to\mathcal D$ strictly over $B$. Indeed the path in a
homotopy pullback triple is supplied for $s$ by the section homotopies,
and for $\kappa$ by naturality. Use a numerable universal principal bundle
$EG\to B$ and the actual pullbacks
\[
 F=E\times_B EG,\qquad U=\mathcal D\times_B EG .
\]
They model the homotopy fibers since $EG$ is contractible and the bundle
is a fibration. Pullback gives an equivariant map $\widetilde\kappa:F\to U$.
The orbit in $F$ models the connecting map, as is seen by lifting loops in
the universal bundle. We choose the convention for $G\simeq\Omega B$
accordingly.

On underlying spaces $U\simeq\fib(\widehat f)$ is $c$-connected.
Indeed $f$ induces isomorphisms through degree $c$, preserved by the
natural completion exact sequence with outer terms
$\operatorname{Ext}^1_{\Z}(\Z[1/\ell]/\Z,\pi_j Z)$ and
$\operatorname{Hom}_{\Z}(\Z[1/\ell]/\Z,\pi_{j-1}Z)$ in degree $j\ge2$.
This sequence holds for nilpotent spaces \cite[Theorem 11.1.2]{MP}.
Here the completed spaces are simply connected. The product of the
chosen sections splits $\widehat f$ up to homotopy.
In particular $\pi_{c+1}(\widehat f)$ is split surjective and
$\fib(\widetilde\kappa)$ is $(c-1)$-connected.
For $Z=E,B$, completion induces an isomorphism on $\pi_2=\Z/2$
by the same exact sequence. Hence $D_Z=\fib(Z\to\widehat Z)$
is simply connected. The arithmetic square gives
$D_Z\simeq\fib(Z_{\Q}\to(\widehat Z)_{\Q})$ for $Z=E,B$
\cite[Corollary 11.1.3 and Theorem 13.1.4]{MP}.
This is the fracture square for a nilpotent space local at the set
of all primes, so there is no finite-type hypothesis. We rationalize
the whole product. Computing the total homotopy fiber
of the completion square in the two orders gives
\[
 \fib(\widetilde\kappa)\simeq\fib(D_E\to D_B).
\]
In each step positive homotopy groups in degrees at least two are
extensions of rational kernels by rational cokernels, hence uniquely
divisible. Simple connectivity now gives rationality.

For a strict action with a fixed endpoint work in compactly generated
spaces. Put $\mathcal T=\operatorname{Map}(EG,U)$ with
$(h\cdot g)(e)=h(eg^{-1})g$. The point $e\mapsto(s([e]),e)$ is fixed.
Take $A$ to be the path model of the homotopy fiber over this point
of the map sending $x\in F$ to the constant map with value
$\widetilde\kappa(x)$. The action is pointwise on the paths. Evaluation
at a chosen point of $EG$ is a nonequivariant homotopy equivalence, so
$A$ has the asserted underlying properties. Since $\mathcal T\simeq U$
is path connected, there is a point over the basepoint of $F$.
Projection gives $v$ and the orbit of this point gives $a$. Pointed CW
approximations of the underlying spaces can be used for computing
homotopy classes out of CW complexes.
\end{proof}

\begin{prop}\label{prop:coordinate}
Suppose $c=n-1$ in either rank, $c=n-2$ in odd rank, or $c=8$ for
$q=7,8$. Let $\eta_n:S^n\to S^n_{\Q}=K(\Q,n)$ be rationalization and
let $u:G\to S^n_{\Q}$ represent $\theta_{\Q}$. Then
\begin{equation}\label{eq:reduction}
 i\simeq tu,\qquad x=t\eta_n:S^n\to F,\qquad h_F[x]=(ij)_*y
\end{equation}
for some $t:S^n_{\Q}\to F$, where $h_F$ denotes the Hurewicz map.
The class $[x]$ is divisible by every positive integer. On $G_0$
we have $ij\simeq xp$, where $p:G_0\to T\to S^n$ uses degree-one
collapse.
\end{prop}
\begin{proof}
Use the sphere representatives in Lemma~\ref{lem:susp}, now multiplying
with $j\gamma$ last. Call this map $\mu$ and let $\mathrm{pr}$ be
projection onto the last factor. By Lemma~\ref{lem:susp},
$\theta_{\Q}=\pm\frac12\sigma p_k$ is primitive, so
\[
 \mu^*\theta_{\Q}=d_\gamma\,\mathrm{pr}^*\omega_n,\qquad
 d_\gamma=\langle P^*\omega,\gamma_*[S^n]\rangle\ne0 ,
\]
where $\omega_n$ is the rational sphere generator. Every other sphere
has dimension at most $c-1$. This includes the Euler degree $2k+1$
in even rank, and the two degree-seven factors for $q=8$.
Apply Hurder's product argument \cite[\S2]{Hurder} to the strict
action in Lemma~\ref{lem:lift}. Contract the first sphere orbit and
act on its contraction by the remaining factors on the right.
Continuing in order gives $a\mu\simeq(aj\gamma)\mathrm{pr}$.

Choose $b:S^n_{\Q}\to A$ with $[b\eta_n]=[aj\gamma]/d_\gamma$ by rational
locality \cite[Theorem 6.1.1]{MP}. Then $bu\mu\simeq a\mu$, first
checking on the last sphere and using the displayed formula.
The simply connected rational target $A$ is $H\Q$-local
\cite[Theorem 6.1.1]{MP}. Thus precomposition with the rational
homology equivalence $\mu$ is bijective on based classes into $A$
even though $\pi_1G\ne0$. Take $t=vb$. Since $u_*j_*y=1$ in
$H_n(S^n_{\Q})=\Q$, the Hurewicz formula follows. All divisions
were made before applying $v$. Finally $uj\simeq\eta_n p$ by its
cohomology class.
\end{proof}

At connectivity $n-1$, if $H_n(i)=0$ then $x$ is null by the
Hurewicz theorem. In odd rank this finishes the unstable part of
Theorem~\ref{main:both}. In even rank $t\eta_n\simeq *$ by itself
does not justify contracting $t$ on the entire rational sphere.
We address this issue next.

\section{The even rank argument}\label{sec:even}

\begin{lemma}\label{lem:cone}
Let $n\ge3$ be odd, let $R=(S^{n+1})_{\Q}$ and let
$\nu:S^{n+1}\to R$ be rationalization. Write
$\epsilon:S^n_{\Q}\to\Omega R$ for the rational extension of the
suspension unit followed by $\Omega\nu$. If $\epsilon u$ lifts up to
homotopy through $\Omega\nu$ and $t\eta_n\simeq *$, then $tu\simeq *$.
\end{lemma}
\begin{proof}
Let $L=\fib(\nu)$ and $\partial:\Omega R\to L$ be the connecting
map. The suspension unit supplies a null-homotopy of
$\partial\epsilon\eta_n$ and therefore a map
$J:\operatorname{cofib}(\eta_n)\to L$. Its composite with
$L\to S^{n+1}$ is the pinch to $\Sigma S^n$, up to sign. Indeed, for a
unit loop $\lambda$ in $S^{n+1}$ the null-homotopy at time $s$ uses
the point $\lambda(s)$ and the remaining segment of $\nu\lambda$
ending at the basepoint. After projection this is the adjoint of the
unit on the cone, and has degree one on the quotient.

The pinch induces an isomorphism in mod-$\ell$ homology for every
prime $\ell$, since $S^n_{\Q}$ is mod-$\ell$ acyclic in positive
degrees. So does $L\to S^{n+1}$, whose fiber $\Omega R$ is simply
connected and rational. Both spaces compared by $J$ have zero positive
rational homology by the cofiber sequence and the homotopy sequence of
rationalization, respectively. On the reduced integral homology of
the cone of $J$ multiplication by each prime is bijective, and
rationalization gives zero. Hence $J$ is an integral homology
equivalence between simply connected spaces and is a homotopy
equivalence. Extend $t$ over the cofiber. The image of $u$ in the
cofiber corresponds under $J$ to $\partial\epsilon u$, which is null
by the assumed lift.
\end{proof}

\paragraph{Two stable inputs.}
We use reduced suspension spectra. A spectrum starts in degree $b$
if its homotopy groups vanish below $b$. For the four-frame manifold
$V_{N,4}$, Miller's splitting \cite[Theorems A--C]{Miller} gives four
Thom summands $T_j$ over $\Gr_j(\R^4)$, $1\le j\le4$, for the bundle
$\Lambda^2\gamma_j\oplus(N-4)\gamma_j$ on the tautological $j$-plane.
Their bottom and top cell degrees are
\begin{equation}\label{eq:bounds}
 L_j=j(N-4)+\binom j2,\qquad U_j=L_j+j(4-j).
\end{equation}
Here is the obstruction calculation we will use twice. Let $I$ be
the fiber of $\Sp\to H\Z$. The map
$H\Z\to\Sigma I\to\Sigma^2 H\F$ to the first Postnikov section
of $\Sigma I$ represents $\Sq^2\rho_2$. Indeed every stable operation
in this degree factors through reduction by the cofiber sequence
$H\Z\xrightarrow{2} H\Z\to H\F$, and the degree-two part of the
mod-two Steenrod algebra is spanned by $\Sq^2$. The fiber of the Postnikov map
$\Sigma^{b+1} I\to\Sigma^{b+2}H\F$ starts in degree $b+3$.
Thus for $\dim K\le b+2$ the induced map
$[K,\Sigma^{b+1}I]_{\st}\to H^{b+2}(K;\F)$ is injective.
The operation cannot be zero. Otherwise the bottom integral generator of the stable cone
of $\eta:S^{b+1}\to S^b$ would be realizable by a stable map
to $S^b$, by this injectivity and the exact triangle for $I$. The restriction of such a map to the bottom
cell would have degree one and kill $\eta$, a contradiction.
Consequently on a complex of dimension at most $b+2$, an integral
class of degree $b$ is represented by a stable map to $S^b$
exactly when its mod-two second square vanishes.

\paragraph{Correction on four frames.}
Let $q=2k+2$, $V=V_{2k+2,4}$ and $\pi:G\to V$ be frame projection.
Set $a=2k-2$, so $\dim V=2n$. Let $w$ be the pullback of $\omega_W$
and let $v_0$ come from the fundamental cohomology class of the
first-vector sphere $S^{2k+1}$. There is $h\in H^a(V)$ restricting
to a generator on the sphere fiber of $V\to W$, since $H^a(W)$ and
$H^{a+1}(W)$ vanish by the two-column calculation above. The Euler
class of the oriented complement of the four-frame equals $\pm2h$
by restriction to the tangent bundle of the sphere fiber. The
complement is trivialized over $G$ by the remaining columns, so
\begin{equation}\label{eq:top}
 \pi^*h=0\text{ rationally},\qquad \pi^*H^{2n}(V;\Q)=0 .
\end{equation}
Indeed $hv_0 w$ is a top generator over $\Q$ by integration first
over the sphere fiber and then over $T$.

Consider $\alpha=w+hv_0\in H^n(V)$. Write $A,B',C',D'$ for the
standard mod-two generators in consecutive degrees $a,\ldots,a+3$.
In the usual square-free additive basis, reduction of $w,h,v_0$
gives $B'C',A,D'$, respectively. For the generators $z_s$ one has
$\Sq^jz_s=\binom{s}{j}z_{s+j}$ with out-of-range generators zero
\cite[Proposition 2.1 and \S3]{CMV}. Each forgetful projection is injective on mod-two
cohomology by the sphere bundle sequence, since the complementary
bundle is stably trivial. On $W$ the product in degrees $a+1,a+2$
restricts to the top class of $T$, and its factors pull back to
$B',C'$ by degree. The only possible ambiguity for $v_0$ occurs
when $k=2$. There $\Sq^1(AB')=AC'\ne0$, whereas $D'$ and the
reduction of the integral class $v_0$ have zero first square.
Cartan's formula now gives
\[
 \Sq^2(B'C')=(k-1)C'D',\qquad \Sq^2(AD')=(k-1)C'D'.
\]
Here $\Sq^1 C'=\Sq^1 D'=0$. In particular $\Sq^2\rho_2\alpha=0$.

By \eqref{eq:bounds} the first summand ends at $2k+1<n$, the third
starts at $6k-3>n$ and the fourth at $2n$. The only summand carrying
$\alpha$ is $T_2$, with cells from $n-2$ to $n+2$. On this summand
the second square also vanishes by stability. We may therefore realize
the class there by a sphere map. Composing with the stable projection
gives a stable map $V\to S^n$ representing $\alpha$.

\paragraph{One suspension suffices.}
The stabilization unit of $S^{n+1}$ is $(2n+1)$-connected by
Freudenthal. Since $\dim\Sigma V=2n+1$, surjectivity suffices to
realize the suspended stable map by an ordinary map
$\lambda:\Sigma V\to S^{n+1}$. Denote its adjoint by $\lambda^\sharp$.
The rational homotopy of an even sphere gives, as spaces,
\[
 \Omega R\simeq K(\Q,n)\times K(\Q,2n).
\]
The possible Postnikov invariant lies in
$H^{2n+1}(K(\Q,n);\Q)=0$ since $n$ is odd. Normalize the first coordinate
by $\epsilon$. For $(\Omega\nu)\lambda^\sharp$ the first coordinate
is $\alpha_{\Q}$ by adjunction and the second lies in $H^{2n}(V;\Q)$.
After composition with $\pi$ these become $\theta_{\Q}$ and zero
by \eqref{eq:top}. They are the coordinates of $\epsilon u$, since
$H^{2n}(S^n_{\Q};\Q)=0$. This supplies the lift in
Lemma~\ref{lem:cone}. Proposition~\ref{prop:coordinate} and
Section~\ref{sec:relative} finish Theorem~\ref{main:both}.

\section{One less degree of connectivity in odd rank}\label{sec:odd}
Assume $q=2k+1$, $F$ is $(n-2)$-connected and $H_n(i)=0$.
Let $x:S^n\to F$ be as in \eqref{eq:reduction}. Write
$X=\Sigma^\infty F$ and $I=\fib(\Sp\to H\Z)$ for the fiber of the
unit of integral homology on spectra. In stable formulas we use sphere
notation for the corresponding sphere spectra.

\begin{lemma}\label{lem:eta}
The stable class of $x$ factors through the stable Hopf element
$\eta:S^n\to S^{n-1}$.
\end{lemma}
\begin{proof}
The Hurewicz kernel is the image of
$\pi_n(I\wedge X)\to\pi_n X$. A lift $\Sigma\Sp\to I$ of $\eta$
induces the surjection $\Z\to\Z/2$ in degree one, sending the unit to
$\eta$. Both spectra vanish below degree one. The long exact sequence
therefore shows that the cofiber starts in degree two. Since $X$ starts in degree $n-1$, smashing that cofiber
with $X$ gives no homotopy below $n+1$. Thus
$\pi_n(\Sigma X)\to\pi_n(I\wedge X)$ is onto. Its composite to
$\pi_n X$ is precomposition with $\eta$ up to sign.
\end{proof}

Let $V'=V_{2k+1,4}$ and let $p':V'\to T\to S^n$ be the two-frame
projection followed by degree-one collapse. Its source has dimension
$2n-4$. In \eqref{eq:bounds} the second summand $T_2$ now ranges from
$n-4$ to $n$, with a single top cell. We show that the collapse of
that cell followed by $\eta$ is stably zero.

Put $L=\Gr_2(\R^4)$, write $\gamma$ for its tautological plane, and
set $a=w_1(\gamma)$, $b=w_2(\gamma)$ and $l=2k-3$. The Thom bundle
$\xi=\det\gamma\oplus l\gamma$ has rank $n-4$. Its classes satisfy
\[
 w_1(\xi)=0,\qquad
 w_2(\xi)=b+\binom{l+1}{2}a^2 .
\]
The inverse of $1+a+b$ is the total class of a real plane.
Its degree-three and degree-four terms give $a^3=0$ and $a^2b=b^2$.
The class $b^2$ evaluates to one on $L$ modulo two. In fact the two
sections of $\gamma$ obtained by projecting two fixed orthonormal
vectors vanish simultaneously only on the orthogonal complement of
their span. In graph coordinates the derivative is an isomorphism.

Choose an integral Thom class $U$, let $\bar U=\rho_2 U$, and write
$\beta$ for the integral Bockstein. The degree-$(n-2)$ class
$U\beta(a)$ reduces to $\bar U a^2$. The Thom identity and Cartan's
formula give
\begin{equation}\label{eq:thom}
 \Sq^2(\bar U a^2)=
 \bar U\bigl(w_2(\xi)a^2+a^4\bigr)=\bar U b^2\ne0 .
\end{equation}
The products here use the Thom module structure.

To see the effect on the attaching map, use the stable exact triangle
\[
 S^{n-2}\longrightarrow\Sigma^{n-2}H\Z
 \longrightarrow\Sigma^{n-1}I\longrightarrow S^{n-1}.
\]
The third spectrum starts in degree $n$ with group $\Z/2$. Stable maps
to it from $T_2$ are therefore classified by $H^n(T_2;\F)$.
Under this identification the middle arrow induces $\Sq^2\rho_2$.
By \eqref{eq:thom} its image contains the class of top collapse followed
by the bottom generator of $\Sigma^{n-1}I$. The last arrow sends this
generator to $\eta$. Exactness proves the asserted vanishing. Every
stable map $T_2\to S^n$ factors through top collapse by dimension, so
Lemma~\ref{lem:eta} annihilates this component of $xp'$.

The other stable components of $p'$ are torsion by rational stable
cohomotopy of finite complexes. Indeed the first summand ends at
$2k<n$, the fourth starts above $n$, and the third starts at $6k-6$,
which exceeds $n$ for $k\ge3$. When $k=2$, $V'=\SO(5)$ has rational
cohomology of dimension one in degree seven. The second summand
accounts for it since both $L$ and $\xi$ are orientable. For $L$ this
follows from $TL=\operatorname{Hom}(\gamma,\gamma^\perp)$.
Thus the third summand contributes nothing rationally also in this
case. Any torsion component $v$ of order $b$ satisfies
$[x]v=x'(bv)=0$ stably by writing $[x]=b x'$ and using bilinearity.

Finally the stabilization unit of $F$ is $(2n-3)$-connected. It detects
nullity on the $(2n-4)$-dimensional $V'$ by Freudenthal. Thus $xp'$
is ordinarily null. Precompose with $G_0\to V'$ and use
\eqref{eq:reduction}. This proves the unstable assertion of
Theorem~\ref{main:odd}, and Section~\ref{sec:relative} gives its
equivalent lift condition.

\section{The exceptional subgroup in ranks seven and eight}
\label{sec:exceptional}

We prove Theorem~\ref{main:small}. Here $n=11$. The extra step is
to handle the first two stable stems together. Let $J=G_2\subset
\SO(7)$ be the group of automorphisms of the octonions acting on the
imaginary part.

\begin{lemma}\label{lem:g2}
Let $F$ be $8$-connected. Suppose $x:S^{11}\to F$ has $h_F[x]=0$
and $[x]\in24\pi_{11}F$. Then $4[x]=0$ and $xu$ is ordinarily null
for every based $u:J\to S^{11}$.
\end{lemma}
\begin{proof}
Use Oka's CW model of $J$ with cells in dimensions
$0,3,5,6,8,9,11,14$ and denote its skeleta by subscripts.
Put $M=\operatorname{cofib}(2:\Sp\to\Sp)$ and $M_a=\Sigma^a M$.
See \cite[Theorem~4.5 and the discussion following it]{Oka}.
Since $H^9(J;\Z)=\Z/2$, the cellular incidence of the nine-cell
on the eight-cell is $\pm2$. Thus $J_9/J_6$ is stably $M_8$.
Attaching the eleven-cell gives the stable sequence for $Y=J_{11}/J_6$
\begin{equation}\label{eq:oka}
 S^{10}\longrightarrow M_8\longrightarrow Y
 \xrightarrow{t}S^{11}\xrightarrow{\delta}\Sigma M_8 .
\end{equation}
The projection of $\delta$ onto $S^{10}$ is $\eta$. To see this, use
$H^*(J;\F)=\F[u_3]/(u_3^4)\otimes\Lambda(u_5)$.
Indeed $\Sq^2u_3=u_5$, $\Sq^1u_3=0$ and the Adem relation gives
$\Sq^1u_5=u_3^2$. Hence $\Sq^1(u_3u_5)=u_3^3$ and
$\Sq^2(u_3^3)=u_3^2u_5\ne0$. This last operation survives on
collapsing the cells through degree eight, since the incidence
of the nine-cell on the eight-cell is two. On the resulting
two-cell complex it detects the stable Hopf element.

Use $X$ and $I$ as in Section~\ref{sec:odd}. We claim that
\begin{equation}\label{eq:dual}
 \operatorname{im}\bigl(\delta^*:
 [\Sigma M_8,X]_{\st}\to\pi_{11}X\bigr)
 =\ker\bigl(\pi_{11}X\longrightarrow H_{11}(F)\bigr).
\end{equation}
Write $\mathbb D$ for Spanier--Whitehead duality. Dualizing the cofiber of two
gives $\mathbb D M\simeq\Sigma^{-1}M$, with top quotient dual to bottom
inclusion up to sign. Thus $\Sigma^{11}\mathbb D(\Sigma M_8)\simeq\Sigma M$
and $\ell=\Sigma^{11}\mathbb D\delta:\Sigma M\to\Sp$ restricts to $\eta$
on the bottom $S^1$. It lifts to $\widetilde\ell:\Sigma M\to I$
since $[\Sigma M,H\Z]_{\st}=0$.

The lift induces isomorphisms on homotopy in degrees one and two.
The cofiber sequence for multiplication by two gives
$\pi_1(\Sigma M)=\pi_2(\Sigma M)=\Z/2$, generated by bottom
inclusion and its composite with $\eta$, respectively.
Their images are $\eta$ and $\eta^2$ in the first two stable stems
\cite{Toda}. Both spectra vanish below degree one.
The cofiber of $\widetilde\ell$ starts in degree three, so its smash
with $X$ starts in degree twelve. Consequently
$\pi_{11}(\Sigma M\wedge X)\to\pi_{11}(I\wedge X)$ is onto.
Under finite duality composition to $\pi_{11}X$ is precisely
$\delta^*$, which proves \eqref{eq:dual}.

The source $\pi_{11}(\Sigma M\wedge X)$ is an extension of two groups
killed by two by the exact sequence of multiplication by two on
$\Sigma X$. This gives the bound four on the stable Hurewicz kernel.
Freudenthal identifies $[x]$ with its stable class, so $4[x]=0$.
By \eqref{eq:oka} and \eqref{eq:dual} we have $xt=0$ stably.
Every stable map $J_{11}\to S^{11}$ factors through $Y$ by dimension
and every stable map $Y\to S^{11}$ is a multiple of $t$. Thus $xu$
vanishes stably on $J_{11}$.

The top cell splits off stably. A framing of the tangent bundle of $J$
gives a stable normal framing and a Pontryagin--Thom map $S^{14}\to J_+$
carrying the generator to the fundamental class. Projection to the reduced
spectrum and collapse of $J_{11}$ gives degree one, hence a stable
section. The remaining component of $xu$ is therefore the composite
of $x$ with an element of $\pi_3^s=\Z/24$. It is zero by divisibility
of $[x]$ by $24$. The stabilization unit of $F$ is 17-connected,
so this proves ordinary nullity on the 14-dimensional $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:small}]
First restrict the orbit to $G_0=\SO(7)$. If $H_{11}(ij)=0$,
Proposition~\ref{prop:coordinate} gives $ij\simeq xp$ with
$h_F[x]=0$ and $[x]$ divisible by $24$. Lemma~\ref{lem:g2} implies
$(ij)|_J\simeq *$ and $4[x]=0$. Hence $ij$ is null after localization
at every odd prime.

At two, use $G_0/J=\mathbb{RP}^7$ and the map
$s:\mathbb{RP}^7\to G_0$ given by conjugating imaginary octonions by
a unit octonion. Its composite with the quotient has degree three
\cite[Proposition 4.2]{FGM}. Only the oddness of this degree is
needed. Thus the composite is a mod-two cohomology
isomorphism, since the top class is the seventh power of the
degree-one class. Multiplication
\[
 \mu:\mathbb{RP}^7\times J\longrightarrow G_0,\qquad
 (t,h)\longmapsto s(t)h
\]
is a map of principal $J$-bundles over this composite, an isomorphism
on the fibers. Monodromy is trivial since $J$ is connected.
Serre comparison gives a mod-two homology equivalence, hence a
$\Z_{(2)}$-homology equivalence by finite generation on the mapping
cone. Both spaces are nilpotent, since connected Lie groups are simple spaces
and the antipodal deck transformation on $S^7$ is homotopic to the
identity. It follows that $\mu$ becomes an equivalence at two.

Apply the product argument of \cite[\S2]{Hurder} once more.
The actual orbit restricted along $s$ contracts since
$\dim\mathbb{RP}^7=7$. Acting on the contraction on the right by $h$
gives $(ij)\mu\simeq((ij)|_J)\operatorname{pr}_2\simeq *$.
Thus $ij$ is null at two as well. Since $G_0$ is finite and nilpotent and
$F$ is simply connected, primewise \emph{localization} detects ordinary
nullity by \cite[Corollary 8.2.4]{MP}. That result requires a finite
nilpotent CW source and a nilpotent target. It imposes no finite-type
condition on the target. This last step uses localization,
whereas Proposition~\ref{prop:coordinate} used completed sections.

For $q=8$, as in \cite[\S6]{Seven}, left multiplication by unit
octonions gives a section $s_8$
of $\SO(8)\to S^7$, $g\mapsto g(1)$. The map
$(t,g)\mapsto s_8(t)j(g)$ is a homeomorphism
$S^7\times\SO(7)\to\SO(8)$. Contract the orbit on this section by
connectivity and act on the right by $j(g)$. This reduces the whole
orbit to $ij$. The converse is immediate.
\end{proof}

\section{A two-stage fiber and the failure of detection}
\label{sec:invisible}

We prove Theorem~\ref{main:invisible}. Recall that $p$ is an odd
prime with $p\le 2k-1$, $h=(p-1)/2$, $s=k-h$ and $d=4s$.
In particular $s\ge1$ and $n-d=2p-3$. The same cohomology operation controls a homology differential on a
projective cycle and the obstruction to nullity on the group.

\paragraph{The two fibrations.}
Let $u:\mathbb F_p\to D=\Q/\Z$ send $1$ to $1/p+\Z$, and use
$\rho_p$ for coefficient reduction. Put $Y=K(\Z,d)$ with fundamental
class $\iota$. Represent the classes
\[
 \psi=u_*\mathcal P^1\rho_p\iota\in H^m(Y;D),\qquad
 \phi=u_*\rho_p p_k\in H^m(B;D)
\]
by based maps to $K(D,m)$, using the geometric realization of a
simplicial abelian group as a topological abelian CW group.
The first Steenrod reduced power $\mathcal P^1$ at $p$ is stable
of degree $2(p-1)$, satisfies the Cartan formula and takes a
degree-two class $a$ to $a^p$ \cite[pp.~1--3]{Rognes}.
For $t=0,1$ set
\[
 \Phi_t(b,y)=\psi(y)+t\phi(b),\qquad
 E_t=\fib(\Phi_t),\qquad f_t:E_t\longrightarrow B\times Y\longrightarrow B .
\]
Use the path model so that the first arrow is a fibration.
Restriction over the basepoint of $B$ gives the same fiber
$F=\fib(\psi)$ in both cases. In the sequence
\[
 K(D,n)\xrightarrow{\lambda}F\longrightarrow Y
                      \xrightarrow{\psi}K(D,m)
\]
the long exact sequence gives the asserted homotopy groups and
identifies $\pi_nF$ with $D$ via $\lambda_\#$. The map $f_0$ is a
product projection. For $f_1$ the inclusion of $B\times\{*\}$ induces
a map of fibrations over $B$ from $\fib(\phi)\to B$ to $f_1$, with
fiber map $\lambda$. Thus up to the boundary sign
\begin{equation}\label{eq:oddprimeboundary}
 i_1\simeq\lambda\circ\Omega\phi .
\end{equation}

Let $B'$ be the homotopy fiber of the rational class
$p_{k,\Q}/p:B\to K(\Q,m)$. The quotient $\Q\to D$ takes this
class to $\phi$, giving a map $B'\to E_1$ over $B$ by the same
slice. The fiber $K(\Q,n)$ of $B'\to B$ has zero reduced mod-$\ell$
homology for every prime $\ell$. For $K(\Q,1)$ this follows by
expressing $\Q$ as the filtered colimit of copies of $\Z$ under
multiplication by $2,3,4,\ldots$ and applying group homology.
The path fibration gives the higher cases by induction.
Serre comparison now makes $B'\to B$ a mod-$\ell$ homology
equivalence. Inverting it after completion and composing with
the completed map to $E_1$ gives the required section.
Also $i_1$ factors through $K(\Q,n)$ by \eqref{eq:oddprimeboundary},
so $G\to F\to F^\wedge_\ell$ is null. By the universal property of
localization this is equivalent to nullity between completions.

\paragraph{The exact Hurewicz kernel.}
For a map $a:X\to K(D,m)$ from a simply connected space the
integral homology Serre spectral sequence gives an exact sequence
\begin{equation}\label{eq:primeedge}
 H_m(\fib(a))\longrightarrow H_m(X)
       \xrightarrow{a_*}D\longrightarrow H_n(\fib(a)).
\end{equation}
Indeed, the fiber $K(D,n)$ has zero homology in degrees strictly
between $0$ and $n$. The only possible differential out of $(m,0)$
or into $(0,n)$ is $d_m$, identified with evaluation of $a$ up
to sign by comparison with the path fibration. The other arrows
are the edge maps.

The image of $\psi_*$ is exactly $u(\mathbb F_p)$. Containment
follows from coefficients. For the reverse inclusion let
\[
 W=\mathbb{CP}^{p}\times(\mathbb{CP}^{1})^{2s-1},\qquad
 a=x_1\cdots x_{2s}\in H^d(W;\Z)
\]
where the $x_j$ are the respective positive degree-two generators.
The real dimension is $2p+4s-2=m$. Use $a$ to map $W$ to $Y$.
By Cartan, $\mathcal P^1\rho_p a$ is the reduction of
$x_1^p x_2\cdots x_{2s}$, with evaluation one. Thus any class in
$H_m(B)$ included by the slice has its evaluation under $\Phi_t$
cancelled by adding a class from $Y$. Apply \eqref{eq:primeedge}
to $\Phi_t$ and project back to $B$. This gives surjectivity of
$(f_t)_*$ on $H_m$. In particular $z_k$ lifts, and doubling its
lift gives a lift of $2z_k$ with zero mod-two reduction.

Apply \eqref{eq:primeedge} instead to $\psi$. It gives
$\ker H_n(\lambda)=u(\mathbb F_p)$ under $H_n(K(D,n))=D$.
The Hurewicz map for $K(D,n)$ and the map $\lambda_\#$ on $\pi_n$
are isomorphisms. Naturality therefore gives
\begin{equation}\label{eq:kernelp}
 \ker(h_F:\pi_nF\to H_n(F))=\lambda_\# u(\mathbb F_p)\cong\Z/p .
\end{equation}
The class corresponding to $\pm2/p$ generates the kernel. It is
divisible by every positive integer in $\pi_nF=D$, although it has
no $p$-th root within the kernel.

\paragraph{Two intermediate spaces.}
Write $A=K(\Q,n)$, $C=K(D,n)$ and let $a:G\to K(\Z,n)$ represent
$\sigma p_k$ with the sign prescribed by the boundary convention
in \eqref{eq:oddprimeboundary}. Then
\begin{equation}\label{eq:twofactors}
 i_1\simeq
 \Bigl(G\xrightarrow{a}K(\Z,n)
 \xrightarrow{1/p} A\xrightarrow{\mathrm{quot}} C
 \xrightarrow{\lambda} F\Bigr).
\end{equation}
The map $\Z\to\Q\to D$ sends $1$ to $1/p+\Z$, so it equals
$u\circ\rho_p$. Thus \eqref{eq:twofactors} also gives a factorization
through $K(\mathbb F_p,n)$ in both ranks.

The mod-$\ell$ acyclicity of $A$ proved above for every prime
makes its reduced integral homology uniquely divisible. Since
$n$ is odd, this leaves just $\Q$ in degree $n$ by the rational
calculation \cite[Proposition~6.7.2]{MP}.

We claim that $M(i_1)=0$ in the homotopy category of $H\Z$-modules,
where $HT$ is the Eilenberg--Mac Lane spectrum of $T$ and
$M(X)=H\Z\wedge\Sigma^\infty X$. The rational fundamental
class gives an equivalence $M(A)\simeq\Sigma^n H\Q$ by the homology
calculation. By free module adjunction, maps from $M(K(\Z,n))$
to $\Sigma^n H\Q$ are classified by $H^n(K(\Z,n);\Q)$. Evaluation
on $H_n$ is an isomorphism by universal coefficients since $\Q$ is injective.
Thus the map induced by $1/p$ factors through the integral fundamental
class $M(K(\Z,n))\to\Sigma^n H\Z$ followed by $1\mapsto 1/p$.
As $\Sigma^n H\Z$ is free on one generator, the composite
$\Sigma^n H\Z\to M(A)\to M(C)\to M(F)$ is determined by the element
$H_n(\lambda)(1/p+\Z)=0$ in $\pi_n M(F)$. This proves the claim.
For any abelian group $T$, taking the derived smash product over
$H\Z$ with $HT$ or mapping into shifts of $HT$ as modules gives
the two vanishing assertions with coefficients in $T$.

The only positive homotopy degree that could survive is $n$,
by the factorization through $C$. An $n$-sphere in $G$ classifies
a real bundle on $S^{4k}$ whose $p_k$-number is divisible by
$(2k-1)!$ by complexification and Bott integrality
\cite[Chapter~20, Corollary~9.8]{Husemoller}. Hence it has zero
image in $D$ since $p\le 2k-1$. We will need the stable version
of this argument as well.

\paragraph{The obstruction on the group.}
Exactness of based homotopy classes for the fiber sequence of $\psi$
gives
\begin{equation}\label{eq:Puppeprime}
 H^{d-1}(G;\Z)\xrightarrow{\ u_*\mathcal P^1\rho_p\ }
 H^n(G;D)\xrightarrow{\lambda_*}[G,F]_* .
\end{equation}
The first arrow represents $\Omega\psi$ up to sign by stability.
Thus $i_1$ is null exactly when $u_*\rho_p\sigma p_k$ is in the image
of the first arrow.

The reduced power on the orthogonal generators is classical
\cite[\S14, pp.~432--433]{BS}. We give the calculation to track
the integral classes before passage to $D$. On splitting into oriented
planes with Euler roots $x_i$, set $y_i=x_i^2$ and let $e_j$ denote
the elementary symmetric polynomials in the $y_i$. Then $p_j$
restricts to $e_j$ modulo $p$. We may first work in a sufficiently
large odd rank, where restriction to the splitting space is injective
\cite[Theorem~7.1]{BCM}, and then restrict to either rank in the
theorem. Write $S_j=\sum_i y_i^j$. Since
$\mathcal P^1 y_i=2y_i^{h+1}$, the Cartan formula gives
\[
 \mathcal P^1 e_s
 =2\sum_i y_i^{h+1}e_{s-1}(y_1,\ldots,\widehat y_i,\ldots)
 =2\sum_{b=0}^{s-1}(-1)^b e_{s-1-b}S_{h+1+b}.
\]
Modulo products of positive-degree classes only the last term can
survive. Newton's identity gives $S_k\equiv(-1)^{k-1}k e_k$ modulo
such products, without division by $k$. Suspension kills the products
and commutes with reduced powers. On $G$ we obtain
\begin{equation}\label{eq:reducedprime}
 \mathcal P^1\rho_p\sigma p_s
     =2(-1)^h k\,\rho_p\sigma p_k .
\end{equation}
If $p\nmid k$, multiply $\sigma p_s$ by an integral representative
of the inverse coefficient modulo $p$. This gives the required
preimage in \eqref{eq:Puppeprime}.

Suppose $p\mid k$. It suffices to rule out a preimage on $G_0$.
With $a_j=\rho_p\sigma p_j$ on this group we have
\[
 H^*(G_0;\mathbb F_p)=\Lambda_{\mathbb F_p}(a_1,\ldots,a_k),
 \qquad |a_j|=4j-1 .
\]
Indeed $V_{2j+1,2}$ is a mod-$p$ homology sphere by the Euler
number two. Its top generator pulls back up to a unit to $a_j$ in
rank $2j+1$ by Section~\ref{sec:norm}. The lower generators restrict
to the corresponding classes on $\SO(2j-1)$. Starting with $\SO(1)$,
Leray--Hirsch for each two-frame projection gives the exterior basis,
with odd squares zero.

In degree $d-1$ the only indecomposable generator is $a_s$, and
$\mathcal P^1a_s=0$ by \eqref{eq:reducedprime}. The Cartan formula
preserves decomposability in positive degrees. To separate $a_k$
from this image after change of coefficients, evaluate on
\[
 v=\left(\prod_{j=1}^{k-1}\sigma p_j\right)\frown[G_0]
                 \in H_n(G_0;\Z).
\]
Every decomposable in degree $n$ pairs to zero modulo $p$, since
multiplication by $a_1\cdots a_{k-1}$ repeats a generator. But $a_k$
pairs to a unit by the exterior basis. Applying $u$ preserves the
distinction between the two evaluations. This rules out a preimage
without assuming that $u_*$ is injective on cohomology.

\paragraph{Stability and localization.}
The map $\psi$ is based homotopic to the infinite loop map induced by
\[
 \Sigma^d H\Z\longrightarrow\Sigma^d H\mathbb F_p
   \xrightarrow{\mathcal P^1}\Sigma^m H\mathbb F_p
   \longrightarrow\Sigma^m HD ,
\]
since both maps represent the same class in $H^m(Y;D)$. The homotopy
fiber $L$ of this spectrum map satisfies $\Omega^\infty L\simeq F$.
Under the suspension spectrum adjunction,
the class of any map to $F$ corresponds to its suspension spectrum
map followed, using this equivalence, by the counit to $L$.
Consequently any essential map to $F$ remains stably essential.

The factorization through $K(\mathbb F_p,n)$ gives nullity after
rationalization and after localization at every $\ell\ne p$.
Since $G$ is a finite nilpotent CW complex up to homotopy and $F$
is simply connected, \cite[Corollary~8.2.4]{MP} forces a nonnull $i_1$ to remain nonnull
at $p$. The assertion about completion followed from the
factorization through $K(\Q,n)$. This proves Theorem~\ref{main:invisible}.

\begin{proof}[Proof of Theorem~\ref{main:ghost}]
The assertion about $H\Z$ was proved just after \eqref{eq:twofactors}.
For the ghost assertion, first observe that $\Sigma^\infty A\simeq\Sigma^n H\Q$.
Indeed a telescope of $n$-spheres with successive degrees
$2,3,4,\ldots$ maps to $A$ by classes of degrees $1,1/2,1/6,\ldots$
in $\Q$. This is an integral homology equivalence of simply
connected spaces. After stabilization the telescope has just
$\pi_n=\Q$, by finiteness of the positive stable stems \cite[Theorem~6.7.1]{MP}.
Thus all degrees except $n$ vanish on the stable homotopy groups
of the composite.

In degree $n$, the stable Hurewicz map of $\Sigma^\infty C$ is an
isomorphism onto $D$ by connectivity. Write $h^s$ for integral
stable Hurewicz. For $y\in\pi_n^s G$, its image at $C$ is therefore
\[
             \frac{1}{p}\langle\sigma p_k,h^s(y)\rangle+\Z .
\]
We show that the integer in the pairing is divisible by $(2k-1)!$.
Pull the universal bundle back by the evaluation map
$\Sigma G\to B$ and let $\xi\in\widetilde{KU}^0(\Sigma G)$ be its
reduced complexification. Positive-degree cup products on a
suspension vanish. Newton's identity for the Chern character gives
\[
       \operatorname{ch}_{2k}(\xi)
       =-\frac{c_{2k}(\xi)}{(2k-1)!}
       =\pm\frac{\Sigma(\sigma p_k)}{(2k-1)!}.
\]
Represent $y$ after $2b+1$ suspensions by a map
$S^{4k+2b}\to S^{2b}\wedge\Sigma G$ for $b$ sufficiently large.
Take the external product of the Bott generator on $S^{2b}$ with
$\xi$ and pull it back by this map. The Chern character of the
Bott generator is an integral generator in top degree, and the
top Chern character of any reduced complex class on the source
sphere has integral evaluation by Bott periodicity
\cite[Chapter~20, \S9]{Husemoller}. By multiplicativity this
evaluation is $\pm\langle\sigma p_k,h^s(y)\rangle/(2k-1)!$.
This proves the divisibility, hence vanishing in $D$.
Thus the map to $\Sigma^\infty C$ is already a ghost.
It is detected on integral homology by the cycle $v$ above
in odd rank, or by its image in even rank. Postcomposition with
$\lambda$ kills this detection while preserving essentiality
when $p\mid k$.

The telescope above identifies stable endomorphisms of
$\Sigma^\infty A$ with $\operatorname{End}(\Q)$ by evaluation on $\pi_n$.
Indeed the Milnor $\lim^1$ term vanishes since
$\pi_{n+1}(\Sigma^n H\Q)=0$, and the inverse limit is
$\operatorname{Hom}(\varinjlim(\Z\xrightarrow{2}\Z\xrightarrow{3}\cdots),\Q)$.
Thus multiplication by $p$ on $A$ stabilizes to $p$ times the identity.
Inserting it in \eqref{eq:twofactors} kills the composite to $C$,
since the coefficient homomorphism then factors through $\Z\subset\Q$.
Thus $p\,\Sigma^\infty i_1=0$. Nonvanishing when $p\mid k$ follows
from Theorem~\ref{main:invisible}.

For the skeletal assertion take any CW complex $Z$ and map
$b:Z\to G$ with $i_1b$ essential. Restriction to $Z^{(n)}$
induces an isomorphism on $H^{d-1}(-;\Z)$ since $d-1<n$, and an
injection on $H^n(-;D)$. By naturality of \eqref{eq:Puppeprime},
a preimage of the restricted class would therefore give one on $Z$.
Essentiality on the skeleton implies stable essentiality by the
same adjunction. On $Z^{(n-1)}$ the map is null by the factorization
through $C$.

Finally, $C$ is rationally acyclic in positive degrees. This follows
for $K(D,1)$ by expressing $D$ as a filtered union of finite cyclic
groups, and then by induction using path fibrations. Use $A$ in
the first copy of \eqref{eq:twofactors} and $C$ in the second.
The smash product factors through $A\wedge C$, which is simply
connected and integrally acyclic by the reduced K\"unneth theorem.
It is contractible.
\end{proof}

\begin{cor}\label{cor:theories}
The map $i_1$ of Theorem~\ref{main:invisible} induces zero in reduced
homology and cohomology for $KU$, $KO$ and every Morava $K(j)$ at
every prime and every finite height $j\ge1$.
\end{cor}
\begin{proof}
For a ring spectrum $R$ with left unit it suffices to show
$R\wedge\Sigma^\infty i_1=0$. Indeed a cohomology class on $F$
factors through the unit $\Sigma^\infty F\to R\wedge\Sigma^\infty F$
by the left unit law. No commutativity is needed.
At every prime $\ell$, including $2$, the Morava spectra $K(j)$ are
$E_1$-rings with coefficients of characteristic $\ell$
\cite[p.~15]{Mathew}. Thus $K(j)\wedge\Sigma^\infty A$ is contractible
by rationalization, and \eqref{eq:twofactors} applies.

For $KU$ use $C$ instead. For any abelian group $T$ and $n\ge3$,
Yosimura \cite[Theorem~2, p.~294]{Yosimura} identifies the reduced
complex $K$-homology of $K(T,n)$ with its reduced rational homology
graded by parity. Taking $T=D$ gives $\widetilde{KU}_*(C)=0$
by the rational acyclicity proved above. By Wood's equivalence
$KO\wedge\operatorname{cofib}(\eta)\simeq KU$
\cite[Proposition~3.17, (7)]{Mathew}, the Hopf element acts invertibly
on $KO\wedge\Sigma^\infty C$. As $\eta^3=0$ in $\pi_*KO$, this
spectrum too is contractible.
\end{proof}

\section{The sharp threshold in ranks seven and eight}
\label{sec:sharp}

\begin{proof}[Proof of Corollary~\ref{cor:sharp}]
For $p=k=3$ we have $(d,n)=(8,11)$ and the test manifold in
Section~\ref{sec:invisible} is
$\mathbb{CP}^3\times(\mathbb{CP}^1)^3$.
Theorem~\ref{main:invisible} gives $c_0(q)\ge8$ and
Theorem~\ref{main:small} gives $c_0(q)\le8$ in both ranks.
We now restrict the actual connecting map to $J=G_2$.

The restriction $P|_J:J\to V_{7,2}$ is an $S^3$-bundle.
Indeed an orthonormal pair $a,b$ of imaginary octonions extends to
a basic triple by choosing a unit vector orthogonal to the quaternion
algebra spanned by $1,a,b,ab$. These choices form the unit sphere
bundle of a real four-plane bundle. The space of basic triples is
$G_2$, by the unique automorphism taking a fixed basic triple to a
given one \cite{Baez}. Forgetting the third vector is $P|_J$.

The simply connected base $V_{7,2}$ has integral cohomology only in
degrees $0,6,11$ by Section~\ref{sec:norm}.
The two rows of the Serre spectral sequence lie in degrees $0$ and $3$.
The differential $d_4$ vanishes for degree reasons. Hence $H^7(J;\Z)=0$ and
\[
 (P|_J)^*:H^{11}(V_{7,2};\Z)\xrightarrow{\ \cong\ } H^{11}(J;\Z).
\]
In particular $(\sigma p_3)|_J=\pm2(P|_J)^*\omega$ is twice a generator
up to sign. By universal coefficients this generator evaluates to
one on an integral cycle, since $\operatorname{Ext}(H_{10}(J),\Z)$
is torsion and $H^{11}(J;\Z)$ is free. Hence $\sigma\phi|_J$ has
value $\pm2/3$ in $D$ on that cycle.

Apply \eqref{eq:Puppeprime} with $J$ in place of $G$. Its first
group is $H^7(J;\Z)=0$. Thus the nonzero class just found has
nontrivial image in $[J,F]_*$ and
$\Sigma^\infty(i_1|_J)\ne0$ by the same adjunction.
Precomposition preserves vanishing on homotopy groups and cannot
increase additive order. Theorem~\ref{main:ghost} thus gives a
ghost of order three on $J$ and already on $J_{11}$, by the
skeletal argument in its proof.
\end{proof}

Thus both conclusions of Lemma~\ref{lem:g2} fail at connectivity
seven. Indeed $i_1j\simeq x c P$, where $c:V_{7,2}\to S^{11}$
is a degree-one collapse and $x:S^{11}\to C\to F$ represents
$\pm 2/3$ via $\lambda$, by the suspension formula on $G_0$.
The class $[x]$
is divisible by $24$ and Hurewicz-trivial, but $4[x]\ne0$ by
\eqref{eq:kernelp}. Moreover $x$ composed with $(cP)|_J$ is essential.

\paragraph{Other ranks.}
Each odd prime divisor $p$ of $k$ gives a fiber of connectivity
$d-1=4k-2p+1$, hence the lower bound $4k-2p+2$ on $c_0(q)$.
For example $p=k=5$ gives a fiber of connectivity eleven in ranks
eleven and twelve. If $3\mid k$, Theorems~\ref{main:both}
and~\ref{main:odd} give, together with this lower bound,
\[
 4k-4\le c_0(2k+1)\le 4k-3,\qquad
 4k-4\le c_0(2k+2)\le 4k-2 .
\]
Among the odd prime divisors the smallest gives the largest lower
bound. If $p\mid k$ then $s\ge(k+1)/2$, whereas $s=1$ implies
$p=2k-1>k$ and gives a null map. This family supplies no counterexample
when $k$ is a power of two.

\paragraph{Why the fiber matters.}
In the examples $\pi_nF=\Q/\Z$ is not finitely generated.
If $F$ is simply connected with finitely generated homotopy groups
in each degree, the completed sections alone imply $i\simeq *$.
Indeed $E$ and $B$ also have finitely generated homotopy groups by
the long exact sequence and finite type of $B$. Theorem~4.5.2 and
Proposition~11.2.5 of \cite{MP} identify the completion of $F$
with the fiber of the completed map. By naturality the section
makes the composite $G\to F\to F^\wedge_\ell$ null for every $\ell$.
Now apply \cite[Corollary~13.1.2]{MP} with finite nilpotent source $G$.

If instead $f$ admits sections after \emph{localization} at each
prime, the conclusion holds for any simply connected $F$.
Indeed $E$ is then simply connected, localization preserves the
fiber sequence, and the localized connecting maps are null.
Apply \cite[Proposition~6.2.5 and Corollary~8.2.4]{MP}.
Thus the sharp threshold concerns completed sections.


\clearpage
\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{3pt}
\setlength{\parskip}{0pt}

\bibitem{AS}
M.~Arkowitz and J.~Strom,
\href{https://doi.org/10.2140/agt.2001.1.381}{Homotopy classes that are trivial mod $\mathcal F$},
\emph{Algebr. Geom. Topol.} \textbf{1} (2001), 381--409.

\bibitem{Baez}
J.~C.~Baez,
\href{https://math.ucr.edu/home/baez/octonions/node14.html}{The octonions},
\emph{Bull. Amer. Math. Soc.} \textbf{39} (2002), 145--205.

\bibitem{BH}
A.~Borel and F.~Hirzebruch,
\href{https://hirzebruch.mpim-bonn.mpg.de/id/eprint/160/1/22_Characteristic\%20classes\%20and\%20homogeneous\%20spaces\%20II.pdf}{Characteristic classes and homogeneous spaces, II},
\emph{Amer. J. Math.} \textbf{81} (1959), 315--382.

\bibitem{BS}
A.~Borel and J.-P.~Serre,
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/borelserre.pdf}{Groupes de Lie et puissances r\'eduites de Steenrod},
\emph{Amer. J. Math.} \textbf{75} (1953), 409--448.

\bibitem{BCM}
R.~R.~Bruner, M.~Catanzaro and J.~P.~May,
\href{https://www.math.uchicago.edu/~may/CHAR/charclasses.pdf}{\emph{Characteristic classes}},
lecture notes.

\bibitem{CMV}
M.~\v{C}adek, M.~Mimura and J.~Van\v{z}ura,
\href{https://jasoncantarella.com/downloads/integral_homology.pdf}{The cohomology rings of real Stiefel manifolds with integer coefficients},
\emph{J. Math. Kyoto Univ.} \textbf{43} (2003), 411--428.

\bibitem{Christensen}
J.~D.~Christensen,
\href{https://jdc.math.uwo.ca/papers/ideals.pdf}{Ideals in triangulated categories: phantoms, ghosts and skeleta},
\emph{Adv. Math.} \textbf{136} (1998), 284--339.

\bibitem{FGM}
B.~Ferlengez, G.~Granja and A.~Milivojevi\'c,
\href{https://nyjm.albany.edu/j/2021/27-48p.pdf}{On the topology of the space of almost complex structures on the six sphere},
\emph{New York J. Math.} \textbf{27} (2021), 1258--1273.

\bibitem{Ganea}
T.~Ganea,
\href{https://www.maths.ed.ac.uk/~v1ranick/papers/ganea3.pdf}{A generalization of the homology and homotopy suspension},
\emph{Comment. Math. Helv.} \textbf{39} (1965), 295--322.

\bibitem{Hoo}
C.~S.~Hoo,
\href{https://doi.org/10.4153/CJM-1968-076-7}{Maps which induce the zero map on homotopy},
\emph{Canad. J. Math.} \textbf{20} (1968), 759--768.

\bibitem{Hovey}
M.~Hovey,
\href{https://doi.org/10.1093/qmath/hal013}{On Freyd's generating hypothesis},
\emph{Quart. J. Math.} \textbf{58} (2007), 31--45.

\bibitem{Hurder}
S.~Hurder,
\href{https://homepages.math.uic.edu/~hurder/papers/39manuscript.pdf}{A product theorem for $\Omega B\Gamma_G$},
\emph{Topology Appl.} \textbf{50} (1993), 81--86.

\bibitem{Flat}
S.~Hurder,
\href{https://arxiv.org/abs/2311.09160}{Characteristic classes for flat $\mathrm{Diff}(M)$-foliations},
arXiv:2311.09160 (2023).

\bibitem{Husemoller}
D.~Husemoller,
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/husemoller.pdf}{\emph{Fibre Bundles}},
third edition, Graduate Texts in Mathematics 20, Springer, 1994.

\bibitem{Kahn}
D.~W.~Kahn,
\href{https://msp.org/pjm/1965/15-2/pjm-v15-n2-p13-p.pdf}{Maps which induce the zero map on homotopy},
\emph{Pacific J. Math.} \textbf{15} (1965), 537--540.

\bibitem{Kuosa}
N.~Kuosa,
\href{https://hexagonmath.org/2612.05225v1}{A connectivity criterion for the Hurder--Vogt frame orbit},
Hexagon 2612.05225v1 (2026).

\bibitem{Five}
N.~Kuosa,
\href{https://hexagonmath.org/2612.05485v1}{Projective Haefliger structures and the Hurder--Vogt problem in codimension five},
Hexagon 2612.05485v1 (2026).

\bibitem{Seven}
N.~Kuosa,
\href{https://hexagonmath.org/2612.05666v1}{The smooth Hurder--Vogt frame orbit in codimensions seven and eight},
Hexagon 2612.05666v1 (2026).

\bibitem{List}
R.~Langevin,
\href{https://www.foliations.org/surveys/FoliationProblems1992.pdf}{A list of questions about foliations},
Rio de Janeiro problem list (1992), contributions of E.~Vogt and S.~Hurder, F.2 and F.5.

\bibitem{Maruyama}
K.~Maruyama,
\href{https://arxiv.org/abs/math/0208194v3}{$\pi_*$-kernels of Lie groups},
\emph{Trans. Amer. Math. Soc.} \textbf{358} (2006), 2335--2351.
Numbering follows arXiv:math/0208194v3.

\bibitem{Mathew}
A.~Mathew,
\href{https://math.uchicago.edu/~amathew/Vancouver.pdf}{Examples of descent up to nilpotence},
Springer Proc. Math. Stat. \textbf{242} (2018), 269--311.
Page and equation references follow the linked version.

\bibitem{MP}
J.~P.~May and K.~Ponto,
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/mayponto.pdf}{\emph{More Concise Algebraic Topology: Localization, Completion, and Model Categories}},
University of Chicago Press, 2012.

\bibitem{Miller}
H.~Miller,
\href{https://doi.org/10.1016/0040-9383(85)90012-6}{Stable splittings of Stiefel manifolds},
\emph{Topology} \textbf{24} (1985), 411--419.

\bibitem{NY}
S.~Nariman and M.~Yazdi,
\href{https://arxiv.org/abs/2503.18274v2}{Problem list on foliations and diffeomorphism groups},
arXiv:2503.18274v2 (2025).

\bibitem{Oka}
S.~Oka,
\href{https://doi.org/10.1017/S0013091500017557}{Homotopy of the exceptional Lie group $G_2$},
\emph{Proc. Edinburgh Math. Soc.} (2) \textbf{29} (1986), 145--169.

\bibitem{Rognes}
J.~Rognes,
\href{https://www.mn.uio.no/math/personer/vit/rognes/papers/ustabil.pdf}{\emph{Unstable modules and Sullivan's conjecture}},
lecture notes, 1998.

\bibitem{Frame}
Repository \texttt{Rshin2024/haefliger-thurston},
\href{https://github.com/Rshin2024/haefliger-thurston/blob/cbe0e7a354566a414afcb8fab6786ef5f8e30e67/proof/Frame-orbits.tex}{Rotating a normal frame in ranks five and six},
unrefereed manuscript, revision \texttt{cbe0e7a}, 20 December 2026.

\bibitem{Toda}
H.~Toda, \emph{Composition Methods in Homotopy Groups of Spheres},
Annals of Mathematics Studies 49, Princeton University Press, 1962.
\bibitem{Yosimura}
Z.~Yosimura,
\href{https://doi.org/10.2969/jmsj/02620289}{A note on complex $K$-theory of infinite CW-complexes},
\emph{J. Math. Soc. Japan} \textbf{26} (1974), 289--295.

\end{thebibliography}
\end{document}